\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Strong hyperbolicity and Markov presentations of full holonomy},pdfauthor={Nuutti Kuosa}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\Fol}{\mathcal F}
\newcommand{\RP}{\mathbb{RP}^{1}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ints}{\mathbb Z}
\newcommand{\real}{\mathbb R}
\newcommand{\diver}{\operatorname{div}}
\newcommand{\grad}{\operatorname{grad}}
\newcommand{\intr}{\operatorname{int}}
\newcommand{\Hol}{\operatorname{Hol}}
\title{Strong hyperbolicity and\\Markov presentations of full holonomy}
\author{Nuutti Kuosa\\[-0.2em]
{\small\href{https://orcid.org/0009-0003-4770-6289}{ORCID 0009-0003-4770-6289}}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We construct a smooth transversely projective foliation of a closed
three-manifold with every leaf dense and with a metric for which the
infinitesimal contraction field has strictly positive leafwise divergence.
Its full holonomy admits neither a Markov presentation by disjoint
open ranges nor one by interval branches allowing separate one-sided
words along the branch orbits of shared endpoints. We give a quantitative
proof of a known obstruction. Even modulo null sets, no single partial
Borel map generates a finite-index subrelation of the leaf relation.
A second family admits neither presentation despite cyclic germ
stabilizers. Both constructions also satisfy the logarithmic separation
bound of weak hyperbolicity. For the second family, with angular
measure and two equally likely generators,
we compute the minimum proportion of transitions missed by a subrelation
generated by one partial Borel map. This minimum tends to one half
and equals both the finitizing and hyperfinitizing edge prices for
the induced symmetric edge measure. The optimizing map yields a
hyperfinitizing cut of this weight. No cut into finite components
attains it. Two further nonexpansive suspensions have identical
holonomy on an invariant Cantor set but opposite answers for full
holonomy.
Finally, a minimal suspension admits an interval presentation
with four arcs. On every complete transversal, whenever holonomy
maps between open sets generate the full pseudogroup, two of their
ranges must intersect.
These results concern two versions of the Markov question of
Bonatti, Langevin and Possani.
\end{abstract}

\section{The question and the scope of the answer}

Question D.1.2 in Langevin's list \cite[p.~6]{Langevin}, attributed to
Bonatti, Langevin and Possani, asks ``Is it reasonable to hope that strongly hyperbolic foliations
have a Markov partition?'' Hurder restates the
question as Problem~4.5 in \cite[p.~9]{Hurder}. In codimension one,
infinitesimal transverse contraction defines a tangent vector field.
In their terminology the foliation is strongly hyperbolic if this
field has no sink.
We construct a metric giving this field strictly positive leafwise
divergence, which rules out sinks. Weak hyperbolicity is a separate
condition on the rate of transverse separation. We compare the two
conditions in Section~\ref{sec:separation}. We do not use the change
of metric asked for in D.1.1.

A Markov system can have dense suborbits while missing holonomy.
The question from the 1992 meeting does not specify a generation rule.
We make the rule explicit before stating our result. The first version
uses the numbered compact-set conditions of Bi\'s and Urba\'nski
\cite[Definitions 1--2]{BU}, following the work of Cantwell and
Conlon \cite[\S1]{CC}. The second version
transfers an interval condition for exceptional minimal sets
\cite[Definition 5.1]{IM} to an entire transversal, with an explicit
convention at the ends.

Let $T$ be a complete smooth transversal, allowed to be a disjoint
union of intervals and circles, and let $\Gamma=\Hol(\Fol,T)$.
Each element of this holonomy pseudogroup is a diffeomorphism
between open subsets of $T$, so it preserves interior and boundary
points separately.
We take transversals to be second countable and to meet each leaf
in their interior. We will also discuss boundary contacts.
Generation of a pseudogroup uses compositions, inverses, restrictions
and compatible unions on open sets. In particular every germ is
represented by a finite word.

Two elementary observations guide the constructions. A unique
forward branch puts a restriction on loops based at a point, even
when a separate choice is allowed on each side. Away from the
endpoints, it also puts a restriction on the entire orbit relation.
The second restriction can detect an obstruction even when every
point passes the first test. Neither test requires a metric.

\begin{definition}\label{def:present}
We consider two versions of a \emph{full Markov presentation}, each
required on some complete transversal $T$.
\begin{enumerate}
\item[(M1)] In the open version there are finitely many holonomy maps
$k_i:D_i\to R_i$ between open sets, with pairwise disjoint $R_i$,
$\bigcup_i (D_i\cup R_i)=T$, and nonempty compact sets $K_i\subset R_i$
such that, for every $i,j$,
\[
 K_j\subset k_i^{-1}(K_i)\qquad\text{or}\qquad K_j\cap D_i=\varnothing .
\]
The $k_i$ generate $\Gamma$. We impose the displayed condition
on the compact sets only. We allow partial overlaps $R_j\cap D_i$.
\item[(M2)] In the interval version finitely many nondegenerate compact
intervals or proper closed arcs $I_i$ with disjoint interiors cover
$T$, so $T$ in this version is compact.
Holonomy maps $h_i$ on neighborhoods of $I_i$ satisfy
\[
 h_i(I_i)\cap\intr I_j\ne\varnothing\quad\Longrightarrow\quad
 I_j\subset h_i(I_i).
\]
Every holonomy germ must be represented by words in the restrictions
$h_i|_{I_i}$ and their inverses. The \emph{branch orbit} of a shared
endpoint consists of all points reached from it by such words,
including the empty word. For reachability each step need only be
defined at the current point. To represent a germ we require a single
word on a neighborhood, except that on these orbits we allow a
separate word on each available side. Each such word must agree with
the germ throughout a small half-neighborhood including its endpoint.
At each step the current neighborhood or half-neighborhood must lie
in the domain of the branch being applied, namely $I_i$ for
$h_i|_{I_i}$ and $h_i(I_i)$ for its inverse.
The open extensions supply no additional steps.
\end{enumerate}
\end{definition}

Our nonexistence proofs for (M2) allow separate one-sided words
even at arbitrary points. In (M1) the forward map in our arguments
is $k_i^{-1}$, whereas in (M2) it is $h_i$. We do not assume that a
coding is injective, expanding or even point separating.

\begin{theorem}\label{th:main}
There is a smooth transversely oriented, transversely projective
codimension-one foliation of a closed three-manifold with a smooth
metric for which the infinitesimal contraction field has strictly
positive leafwise divergence. Every leaf is dense. Neither
presentation in Definition~\ref{def:present} exists.
The following known consequence of the projective action holds
on any complete transversal and on every saturated conull Borel
subset for its smooth measure class. The leaf relation has no
finite-index Borel subrelation generated by one partial Borel map.
Here finite index means that each leaf class splits into finitely
many classes of the subrelation, with no uniform bound required.
\end{theorem}

The example is a suspension over a genus-two surface with fibre
$\RP$ and generators $a(x)=101x$ and $b(x)=1-1/x$.
The metric and one-sided germ obstruction already prove the
topological assertion. A separate tree argument proves the measured
assertion and leads to a quantitative result
(Theorem~\ref{th:sharp}). Section~\ref{sec:gaps} treats an invariant
Cantor subset of the fibre. Section~\ref{sec:parabolic} gives a
minimal example with (M2) alone. Hurder's Problem~5.5 \cite[p.~10]{Hurder} concerns
minimal sets. A Markov subpseudogroup with dense orbits as in
\cite[Definitions 19.3--19.4]{Classify} is a different requirement.
See also the discussion of dense subsystems in \cite[\S7]{CC}.

\section{A metric for surface suspensions}\label{sec:metric}

In a foliated chart with transverse coordinate $\theta$ write the
normal length element as $e^{-B}|d\theta|$. Along a plaque the
logarithm of the norm of linear holonomy from $z$ to $z'$ is
$B(z,\theta)-B(z',\theta)$. The differential giving the instantaneous
logarithmic contraction is $d_{\Fol}B$, hence the vector field is
\[
 X=\grad_{\Fol} B,\qquad \diver_{\Fol}X=\Delta_{\Fol}B,
 \qquad \Delta=\diver\grad .
\]
Equivalently $\omega=e^{-B}d\theta$ satisfies
$d\omega=\omega\wedge dB$. This is the contracting orientation in
\cite[pp.~125--126, 134]{BLM}, where the holonomy norm carries the
negative sign in the exponent. The computation here is for a real
normal line. In a transverse change $\theta'=g(\theta)$ with $g'>0$
we need
\begin{equation}\label{eq:change}
 B_{\mathrm{old}}(z,\theta)=B_{\mathrm{new}}(z',g\theta)-\log g'(\theta).
\end{equation}
The added term is constant on plaques. Thus $B$ need only be
locally defined, while its leafwise gradient is global.

There is a general existence result in the analytic setting.
For compact three-manifolds foliated by Riemann surfaces without
a transverse invariant measure, Canales Gonz\'alez
\cite[Theorem 3.4]{Canales} obtains positive normal curvature,
using work of Deroin and Kleptsyn \cite{DK}. For the squared normal
metric $e^{-2B}$ this positivity is exactly the sign
$\Delta_{\Fol} B>0$. This applies to our projective suspensions
with a complex structure on the base. Indeed the hypothesis below
rules out an invariant probability on the fibre. Integrating each
pair $c_s+c_{\bar s}$ against such a probability would give zero
by the chain rule. There is also a smooth route via harmonic measures.
For an initial normal length $\rho|d\theta|$, the harmonic averages
of $u=-\Delta_{\Fol}\log\rho$ have a common positive lower bound
in the absence of an invariant transverse measure
\cite[Theorems 1.1 and B, Lemma 3.1]{DK}. Applying the separation
argument of \cite[Lemma 3.4]{DK} to $u-\varepsilon$ for small
$\varepsilon>0$ gives a smooth $\psi$ with $u-\Delta_{\Fol}\psi>0$.
The new length is $\rho e^\psi|d\theta|$. We give an elementary
construction for the suspensions here, including the smooth
perturbations in Section~\ref{sec:gaps}.

\begin{lemma}\label{lem:metric}
Let $g_1,\ldots,g_m$ be smooth orientation-preserving
diffeomorphisms of a circle with a fixed smooth length coordinate.
List them and their inverses with multiplicities as $g_s$, $s\in S$,
and write $g_{\bar s}=g_s^{-1}$. Suppose
\begin{equation}\label{eq:product}
 C(\theta)=\sum_{s\in S} c_s(\theta)>0\quad\text{everywhere},
 \qquad c_s(\theta)=-\log g_s'(\theta).
\end{equation}
The suspension with handle pairs $(g_i,\id)$ over the closed
oriented surface of genus $m$ admits a smooth Riemannian metric with
$\diver_{\Fol}X>0$.
\end{lemma}

\begin{proof}
Choose distinct points $p_s$ on the unit two-sphere and centered
stereographic coordinates $z_s$. Take $\rho>0$ small enough that
the closed discs of radius $2\rho$ are disjoint. Remove the discs
$|z_s|<\rho$ and join paired circles by cylinders of length $L$,
using collar coordinates
\[
 z_s=\rho e^{-t+i\varphi},\qquad
 (\bar t,\bar\varphi)=(L-t,-\varphi).
\]
The transition is conformal, with $z_s z_{\bar s}=\rho^2 e^{-L}$.
Use a conformal surface metric equal to $dt^2+d\varphi^2$ on the
cylinders and their short collars. Smooth interpolation of the
conformal factor on the core suffices. In dimension two this keeps
the sign of the Laplacian. Take products with the circle, identifying
the fibre at the far end of each cylinder by $\theta\mapsto g_s\theta$.
Constant fibre coordinates define the horizontal foliation.
Core loops have trivial holonomy and crossings of cylinders give
the listed generators. A fibre is a complete transversal.

Fix $0<\delta<\min C/(2m)$, put $d_s=c_s-\delta$, and define on
the punctured sphere
\[
 U(p,\theta)=-\sum_s d_s(\theta)\log\|p-p_s\|_{\real^3}.
\]
For geodesic distance $r$ from $p_s$,
$(\partial_r^2+\cot r\,\partial_r)\log(2\sin(r/2))=-1/2$.
Thus $\Delta U=(C-2m\delta)/2>0$ in the round metric. The formula
extends smoothly at antipodes. Writing $U_s$ for this expression
in the collar extended into the punctured disc gives
\[
 |U_s(t,\varphi,\theta)-d_s(\theta)t|\le M
 \qquad (t\ge-(\log2)/2)
\]
for a finite $M$ independent of $L$, since
$\|p-p_s\|/|z_s|$ extends smoothly and positively.

Work first with $W=LB$. On the core set $W=U$. On each cylinder
extend both end formulas across the common collar
$-(\log 2)/2\le t\le L+(\log 2)/2$ by setting
\[
 W_l=U_s(t,\varphi,\theta),\qquad
 W_r=Lc_s(\theta)+U_{\bar s}(L-t,-\varphi,g_s\theta).
\]
Both functions are strictly subharmonic along the leaves.
Since $c_{\bar s}(g_s\theta)=-c_s(\theta)$,
\[
 W_l=c_st-\delta t+E_l,\qquad
 W_r=c_st-\delta(L-t)+E_r,\qquad |E_l|,|E_r|\le M.
\]
Choose $\delta L>2M+1$. Then $W_l-W_r>1$ near the left end
and $W_r-W_l>1$ near the right end, uniformly in the parameters.

Let $\chi$ be the convolution of the absolute value with a smooth
even nonnegative unit-mass kernel supported in $(-1,1)$. Set
$W=(W_l+W_r+\chi(W_l-W_r))/2$ on the cylinder. Since $\chi(u)=|u|$
for $|u|\ge1$, this formula agrees with $W_l$ near $t=0$ and with
$W_r$ near $t=L$ on both sides of each seam. Since $|\chi'|\le1$,
its Laplacian is a convex combination of the two Laplacians plus
$\chi''(W_l-W_r)|\nabla(W_l-W_r)|^2/2\ge0$.
Consequently $B=W/L$ satisfies \eqref{eq:change} across each seam
and is strictly subharmonic on plaques. Declare the vertical direction
orthogonal to the leaves with the indicated normal length, and pull
the surface metric back to the leaves. This gives a smooth metric
on the closed total space.
\end{proof}

The leafwise Jacobian of the flow is at least $e^{\eta t}$ for
$t\ge0$, with $\eta=\min\diver_{\Fol}X>0$. Thus no open plaque can
remain in a relatively compact plaque for all positive time, since
its area would grow without bound. In particular any equilibrium
is Lyapunov unstable even within its leaf. A periodic orbit cannot
be attracting either, since one leafwise multiplier is one and their
product exceeds one. The field may have zeros.

\section{An obstruction on either side of a point}

We adapt Cantwell and Conlon's graph argument for cyclicity on
Markov minimal sets \cite[Lemma (3.2) and Corollary (3.3)]{CC},
\cite[pp.~464--465, Lemma 1.4]{CC2}
to one-sided germs on a full transversal. For one partial local homeomorphism the
integer difference of iterate lengths also appears in Renault's
groupoid description \cite[\S2]{Renault}. We record the one-sided
argument needed when
several words can meet at a partition point.

\begin{lemma}\label{lem:germ}
Under either generating condition of Definition~\ref{def:present},
the holonomy germs fixing a point and a specified side, restricted
to that side, form a trivial or infinite cyclic group.
\end{lemma}

\begin{proof}
Take vertices $(x,\sigma)$ consisting of a point and an available
side. Draw an edge for the forward branch on this side, recording the
image side at its other end. In (M1) the ranges $R_i$ are disjoint.
In (M2) at most one interval contains a short segment on a given
side. Thus the outdegree is at most one. A branch inverse traverses
the same edge backwards. Every finite subgraph has at most as many
edges as vertices, counting loops and parallel edges. A connected
component has at most one independent cycle, since two cycles and
a path joining them would give a finite violation.

A loop reads as a one-sided germ. Deleting a backtrack preserves the
germ, and the generation hypothesis makes this homomorphism from the
fundamental group of the component surjective. Thus the group is
cyclic. A nonidentity increasing germ has infinite order. For any
fixed number of iterates, a sufficiently close moved point stays
in the domain and moves strictly in one direction.
\end{proof}

\subsection*{Proof of the topological part of Theorem~\ref{th:main}}
Put $x=\tan\theta$, with $\theta$ modulo $\pi$. Choose $q=101$ and
\[
 a(x)=qx,\qquad b(x)=1-1/x,\qquad T_u(x)=x+u .
\]
These are orientation-preserving projective transformations.
Mapping the two pairs of generators of a genus-two surface group to
$(a,\id)$ and $(b,\id)$ respects the surface relation. We have
\[
 bab^{-1}a=T_{1-1/q},\qquad aT_u a^{-1}=T_{qu}.
\]
The subgroup of translations contains $(q-1)\ints[1/q]$, dense
in $\real$. Since $b(\infty)=1$, every orbit is dense. By local
triviality every leaf of the suspension is dense.

The germs of $a$ and $T_{1-1/q}$ at infinity fail to commute on
either side. Indeed distinct translations differ at every finite
point. This contradicts Lemma~\ref{lem:germ} on the fibre. On any
other complete transversal the same leaf has an interior intersection
by density and the local product structure. Holonomy along a path
in the leaf conjugates the stabilizer germs and transports the chosen
side. This excludes every choice of complete transversal.

The same example has a subsystem with every orbit dense. The element
$bT_{1-1/q}$ has a determinant-one representative with trace $2-1/q$.
It is elliptic of infinite order, since a finite-order projective
element would have a lift with roots of unity as eigenvalues and
hence algebraic-integer trace. A rational algebraic integer is an
integer. The element is therefore conjugate to an irrational rotation.
As a single branch on the whole circle, with the whole circle as
compact set, it satisfies all the conditions in (M1) except generation
of the full holonomy.

To check the metric, evaluate all derivatives at the same angle and
put $y=x/(1+x^2)$, with $y=0$ at infinity. Direct differentiation gives
\begin{equation}\label{eq:q}
 \frac1{a'(a^{-1})'b'(b^{-1})'}
 =\bigl(1+(q-q^{-1})^2 y^2\bigr)\,(2-6y+5y^2).
\end{equation}
For instance the second factor is the product of
$2x^2-2x+1$ and $x^2-2x+2$ divided by $(1+x^2)^2$.
For $-1/2\le y\le1/8$ the second factor is at least $5/4$.
For $1/8<y\le1/2$ the first exceeds $1+100^2/64$ and the
second is at least $1/4$. Lemma~\ref{lem:metric} applies.
This is the only step of this obstruction in which the metric
condition enters. \hfill$\square$

\section{The orbit relation after null sets are removed}\label{sec:orbit}

Let $E$ be the countable Borel leaf relation on a complete transversal.
A partial Borel map $f$ with graph in $E$ generates the smallest
equivalence relation $F_f$ containing that graph. For this Borel
argument we extend $f$ by the identity off its domain. Discard the
saturation of the countable boundary of $T$, so that the leaf
classes are holonomy orbits. In (M1) the partial map on the union
of the ranges is single valued. In (M2) the same holds on the
interiors after deleting the saturation of the finitely many
endpoints. Both saturations are countable. Outside them every step in a branch
word occurs in the interior of a permitted domain and is a step of
$f$ or a reverse step. This applies even to words specified only on
one side. Both presentations therefore give $E=F_f$ off a saturated
null set.

The relation of a single countable-to-one Borel endomorphism is
hyperfinite \cite{DJK,Moore}, that is, an increasing union of
Borel equivalence relations with finite classes. In our first example
the closure of the projective group contains every translation
and every $b^{-1}T_u b$. These two unipotent subgroups generate
$\mathrm{PSL}_2(\real)$. Thus the qualitative measured obstruction
here also follows from earlier work. Carri\`ere and Ghys
\cite[Theorems 2--3]{CG} treat translations on the Lie group itself.
The passage to the projective line in Monod
\cite[proof of Theorem 1 and Remark 10]{Monod} gives nonamenability
of our orbit relation. Indeed the action is essentially free,
as each nonidentity projective map fixes at most two points.
See also \cite[\S\S3--4]{Moore}. Hyperfinite relations are amenable,
and hyperfiniteness is stable under finite extensions
\cite[Theorem 8.23(ii)]{Kechris}. Our direct proof keeps track
of the error when edges may be missed.

\begin{lemma}\label{lem:means}
The relation $F_f$ admits Borel probability kernels $\mu_n(x)$
supported on $[x]_{F_f}$ whose $\ell^1$ distance at $x,y$ tends
to zero whenever $xF_f y$. If every $E$-class consists of finitely
many $F_f$-classes, then $E$ itself admits Borel probability kernels
$\mu_n(x)$ supported on $[x]_E$ with
\begin{equation}\label{eq:means}
 \|\mu_n(x)-\mu_n(y)\|_1\longrightarrow0\qquad (xEy).
\end{equation}
This property of $E$ passes between complete transversals, also modulo
saturated null sets for the smooth measure class.
\end{lemma}

\begin{proof}
Two points are $F_f$-equivalent precisely when $f^i x=f^j y$ for
some $i,j\ge0$. This condition is transitive by advancing the shorter
of the two intervening iterates. Hence the empirical probabilities
$n^{-1}\sum_{k=0}^{n-1}\delta_{f^k x}$ for related points differ in
$\ell^1$ by at most $2(i+j)/n$. Enumerate the leaf class of $x$
using a countable list of local holonomy maps. At the boundary, use
local extensions of the transversal and restrict each map to the
Borel set where its source and target lie on the transversal.
Keep the first
representative of each distinct $F_f$-class. The test is Borel by
the iterate criterion. Average the empirical probabilities over these
finitely many representatives. The representatives for $x$ and $y$
can be paired class by class, proving \eqref{eq:means}. The number of
classes need not be uniformly bounded.

Choose Borel maps $p:T\to T'$ and $r:T'\to T$ along leaves, taking
the first available map from countable lists of plaque chains in
a countable foliated atlas.
Then $r_*\mu'_n(p(x))$ works on $T$, since pushforward contracts
the norm. Local smooth diffeomorphisms preserve null sets in both
directions, so countable saturation preserves nullity.
In particular $\partial T\cup\partial T'$ is countable by second
countability. Removing its saturation on both transversals leaves
conull Borel subsets of their interiors.
\end{proof}

From here on $m$ denotes normalized angular Lebesgue measure
$dm=d\theta/\pi$ on $\RP$, so $m(\RP)=1$.
Let $E$ be the orbit relation of a countable group of smooth circle
diffeomorphisms. For a Borel subrelation $F\subset E$, set
\[
 e_F(s)=m\{x:(x,sx)\notin F\}.
\]
All statements allow deletion of an $E$-saturated null set.

\begin{lemma}\label{lem:tree}
Suppose $P,Q$ in the group act freely as a free pair almost everywhere.
Let $F\subseteq E$ be a Borel subrelation admitting Borel probability
kernels supported on $[x]_F$ with \eqref{eq:means} whenever $xFy$. Then
\begin{equation}\label{eq:bound}
 2-e_F(P)-e_F(Q)\ \le\ \int M\,dm,\qquad
 M=\max\{1,|(P^{-1})'|,|(Q^{-1})'|\}.
\end{equation}
\end{lemma}

\begin{proof}
Discard the saturation of the exceptional set. The edges of $P,Q$
give a forest, possibly with many trees in each $E$-class. Given $xEy$,
let $r_y(x)$ be the first member of a fixed word enumeration of
$[y]_E$ lying in the tree of $x$. This rule is Borel by countable
word tests. For fixed $y$ the root is the same at all vertices of
that tree. For a letter $s\in\{P,P^{-1},Q,Q^{-1}\}$ let
$b_s(x,y)$ indicate that the path from $x$ to $r_y(x)$ starts in
direction $s$. All indicators vanish at the root. Set
\[
 p_{n,s}(x)=\sum_{y\in[x]_E}\mu_n(x)(\{y\})\, b_s(x,y).
\]
Enumerate $[x]_E$ by group elements, retaining only the first
occurrence of each point. This makes the sums Borel, and
$\sum_s p_{n,s}\le1$ since at most one indicator is nonzero.
Removing the edge from $x$ to $sx$ places the root in exactly one
of the two components, so $b_s(x,y)+b_{s^{-1}}(sx,y)=1$.
On $\{x:xF sx\}$ it follows that
\[
 |p_{n,s}(x)+p_{n,s^{-1}}(sx)-1|
 \le\|\mu_n(x)-\mu_n(sx)\|_1\longrightarrow0.
\]
Integrate for $s=P,Q$ and use bounded convergence on the retained
edges, keeping the nonnegative terms on the omitted edges. The sum of the two full integrals is
\[
 \int \sum_{s=P,Q}
 \bigl(p_{n,s}(z)+|(s^{-1})'(z)|p_{n,s^{-1}}(z)\bigr)\,dm(z)
 \ \le\ \int M\,dm.
\]
This proves \eqref{eq:bound}.
\end{proof}

\subsection*{Completion of the proof of Theorem~\ref{th:main}}
Write $U_u=b^{-1}T_{-u}b$, so $U_u(x)=x/(ux+1)$.
For $c=q-1$, $t=c/q^7$, set
\[
 P=T_t U_t=\begin{pmatrix}1+t^2&t\\ t&1\end{pmatrix},
 \qquad V=T_c U_c,\qquad Q=VPV^{-1}.
\]
All belong to the holonomy group. To see freeness, multiply the
determinant-one representatives of $P^{\pm1}$ by $q^{14}$.
Their integral reductions modulo $101$ are respectively
$\operatorname{diag}(1,0)$ and $\operatorname{diag}(0,1)$.
As $V$ reduces to $\left(\begin{smallmatrix}2&-1\\-1&1\end{smallmatrix}\right)$,
the four reduced matrices for $P,P^{-1},Q,Q^{-1}$ have distinct
image lines $\infty,0,-2,-1$. Each kernel is the image line of the
inverse letter. Thus every nonempty reduced product still has rank
one modulo $101$, by induction from right to left. A scalar matrix
cannot have this property. Every nontrivial word fixes at most two
projective points, so the pair acts freely off a countable set.

The Euclidean operator norms satisfy
\[
 \|V^{\pm1}\|<11000,\qquad
 \|P^{\pm1}-I\|\le 2t,\qquad
 \|Q^{\pm1}-I\|\le 11000^2\,2t<10^{-3},
\]
using the Frobenius norm for the first two bounds. The angular
derivative of a determinant-one matrix $G$ at the line of a unit
vector $v$ equals $\|Gv\|^{-2}$ by the area formula.
Thus $M\le (1-10^{-3})^{-2}<11/10$. If the asserted finite-index
subrelation existed, Lemma~\ref{lem:means} would give
\eqref{eq:means} for the full relation on the fibre.
Lemma~\ref{lem:tree} with $F=E$ would give $2\le11/10$.
\hfill$\square$

\section{An exact minimum with cyclic germ stabilizers}\label{sec:sharp}

Nondiscrete free pairs of projective maps with dense orbits are
classical. For example, the two elliptics in \cite[Example 4.6]{Moore}
already give cyclic or trivial point stabilizers by the argument
below. They have no common invariant probability, since in coordinates
making one an irrational rotation such a probability would be
angular length and both maps would be rotations. They would commute,
contrary to freeness. Thus earlier results also give qualitative
examples of this type. We choose a family
for which the optimal error can be computed.

For each odd prime $p$
put $\alpha=(p+1)/p$, $d=1/(2p+1)$ and take the new generators
\begin{equation}\label{eq:pair}
 P(x)=\alpha x,\qquad Q(x)=\frac{x+d}{dx+1}.
\end{equation}
Write $E$ for their orbit relation. In this section $f$ ranges over
partial Borel maps on the fibre with graph contained in $E$.
The quantity to be minimized is the probability that a uniformly chosen
one of the two positive generators sends an $m$-distributed point
outside its $F_f$-class.

\begin{theorem}\label{th:sharp}
The genus-two suspension of \eqref{eq:pair} has a metric as in
Lemma~\ref{lem:metric}, every leaf is dense, and each holonomy germ
stabilizer is trivial or infinite cyclic. Neither (M1) nor (M2)
exists on any complete transversal. For the generators in
\eqref{eq:pair} and angular probability on the fibre,
\begin{equation}\label{eq:opt}
 \min_f\frac{e_{F_f}(P)+e_{F_f}(Q)}2
 =1-\frac12\int M\,dm
 =\frac12-\frac{H(\pi/8)+H(\delta)}{\pi},
\end{equation}
where $\delta=\arctan(\alpha^{-1/2})$ and
$H(u)=\arctan(\alpha\tan u)-u$ on $[0,\pi/4]$.
This minimum tends to $1/2$ as $p\to\infty$.
\end{theorem}

\begin{proof}
The rank-one argument above applies modulo $p$ using the matrices
$\operatorname{diag}(p+1,p)$ and
$\left(\begin{smallmatrix}2p+1&1\\1&2p+1\end{smallmatrix}\right)$
and their adjugates. The image lines $\infty,0,1,-1$ are distinct
since $p$ is odd. Each kernel is the image of the inverse letter.
Thus every nonempty reduced product has rank one modulo $p$,
whereas a scalar matrix has rank zero or two.
Hence the group is free and the action essentially free.
A point stabilizer is conjugate into the affine group, hence solvable.
As a subgroup of a free group it is free, so its rank is at most one.
Projective transformations are determined by their germs.

For $r=\sqrt\alpha$, $u=(r+r^{-1})/2$, $v=(r-r^{-1})/2$,
determinant-one representatives are $\operatorname{diag}(r,r^{-1})$
and $\left(\begin{smallmatrix}u&v\\v&u\end{smallmatrix}\right)$.
The trace of the commutator is
$2u^2-(r^2+r^{-2})v^2=2-4v^4\in(-2,2)$.
This elliptic element has infinite order by freeness, hence is
conjugate to an irrational rotation. This proves minimality.

Let $R(x)=(x+1)/(1-x)$, rotation through $\pi/4$. Then
$Q=RP^{-1}R^{-1}$. With $D=(\alpha-\alpha^{-1})^2/4$,
the reciprocal of the product of the four derivatives at $\theta$ is
\begin{equation}\label{eq:rot}
 (1+D\sin^2(2\theta))(1+D\cos^2(2\theta))\ge1+D.
\end{equation}
Indeed the first factor is obtained by multiplying the reciprocals
for $P,P^{-1}$ and the second follows by rotation.
This verifies \eqref{eq:product}.

The empirical kernels of Lemma~\ref{lem:means} for $F_f$ allow
us to apply Lemma~\ref{lem:tree}, giving the lower bound.
To obtain equality, first note that the reciprocals of the four
derivatives are
\[
 a_0\pm a_1\cos(2\theta),\qquad a_0\pm a_1\sin(2\theta),\qquad
 a_0=\frac{\alpha+\alpha^{-1}}2,\quad a_1=\frac{\alpha-\alpha^{-1}}2.
\]
Since $(a_0-1)/a_1=1/(2p+1)<1/\sqrt2$, at least one of the four
derivatives is strictly greater than one at every point.
If $M(x)>1$, choose $s\in\{P,Q\}$ maximizing $(s^{-1})'(x)$ and
put $f(x)=s^{-1}x$.
If $M(x)=1$, both inverse derivatives are at most one, so we can
choose $f(x)=sx$ with $s\in\{P,Q\}$ and $s'(x)>1$. A fixed ordering
resolves ties and makes $f$ Borel.

In both cases the selected letter $t\in\{P,P^{-1},Q,Q^{-1}\}$
satisfies $t'(x)>1$. Hence $(t^{-1})'(tx)=1/t'(x)<1$, so $t^{-1}$
cannot be selected at $tx$. On the free part this prevents double
selection of an undirected edge. The selected edges form a subforest.
Two adjacent
vertices are $F_f$-equivalent exactly when their edge was selected,
because the ambient tree has unique simple paths. Write $A_s$ and
$B_s$ for the sets choosing $s$ and $s^{-1}$ respectively. Thus
\[
 2-e_{F_f}(P)-e_{F_f}(Q)
 =\sum_{s=P,Q}\left(m(A_s)+\int_{B_s}(s^{-1})'\,dm\right)
 =\int M\,dm.
\]

Each inverse derivative is a translate of
$w(t)=(\alpha^{-1}\cos^2t+\alpha\sin^2t)^{-1}$.
The peaks are separated by $\pi/4$ on a circle of length $\pi$.
The function exceeds one for distance $<\delta$ from its peak.
Since $\pi/8<\delta<\pi/4$, the two active arcs overlap on the
short side only. As $w$ is even and strictly decreasing on $[0,\pi/2]$,
the nearer peak determines the maximum there. Splitting at the
midpoint of the short arc between the peaks gives
\[
 \int(M-1)\,dm=\frac2\pi
 \left(\int_0^{\pi/8}(w-1)\,dt+\int_0^\delta(w-1)\,dt\right).
\]
The primitive vanishing at zero is $H$. This proves \eqref{eq:opt},
and uniform convergence $w\to1$ gives the limit.

If either presentation existed on any complete transversal,
Lemma~\ref{lem:means} would give \eqref{eq:means} on the fibre
off a saturated null set. Applying Lemma~\ref{lem:tree} with $F=E$
would give $2\le\int M\,dm\le\alpha<2$, a contradiction.
\end{proof}

At $p=101$ the exact minimum is approximately $0.49731933$.
The simpler inequality $M\le\alpha$ already gives $50/101$.
These numbers concern the stated generators and angular measure.
On any complete transversal, even after deleting a saturated Borel
null set for its smooth measure class, no single partial Borel map
generates a finite-index Borel subrelation of the leaf relation.
Indeed Lemma~\ref{lem:means} needs no uniform bound on the index
and gives the same contradiction with $F=E$.

\begin{proposition}\label{prop:price}
Let $X$ be the invariant conull set of points with trivial
stabilizer for the action generated by \eqref{eq:pair}, and write
$m$ also for its restriction to $X$. View the undirected graph $G$
of $P,Q$ as a symmetric subset of $X\times X$. Push forward $m$
by $x\mapsto(x,sx)$ and its flip to define a probability on $G$,
\[
 \nu=\tfrac14\sum_{s=P,Q}\big((\id,s)_*m+(s,\id)_*m\big).
\]
For symmetric Borel cuts $J\subseteq G$, take the infimum of
$\nu(J)$ separately under the following two conditions on
$G\setminus J$.
\begin{enumerate}
\item[(i)] every component is finite,
\item[(ii)] the connectedness relation is hyperfinite.
\end{enumerate}
These are the finitizing and hyperfinitizing edge prices for $\nu$,
respectively \cite[p.~20, Definitions 6.1 and 6.4]{Tserunyan}.
The definitions allow any finite Borel measure on $G$.
Both equal the minimum in \eqref{eq:opt}. A minimizing cut exists
for (ii) only.
\end{proposition}

\begin{proof}
Each nonidentity group element fixes at most two points, so $X$ is
a co-countable Borel subset of $\RP$ and hence a standard Borel space.
Freeness on $X$ makes $G$ a $4$-regular forest. Symmetry gives
$\nu(J)=\tfrac12\sum_{s=P,Q}m\{x:(x,sx)\in J\}$.
In the parametrization by the initial vertex $y$, reversed edges
$(y,s^{-1}y)$ carry density $(s^{-1})'(y)/4$ with respect to $m$.
Uniform sampling of all four letters at a point of law $m$ would
give density $1/4$ on each branch.

In (i) every retained component is a finite tree. Root each at its
least vertex in a fixed Borel linear order on the circle and orient
its edges towards the root. Both the root and the first step towards
it are Borel choices, as one sees by enumerating the reduced words
whose paths avoid $J$. The root set $Z$ has positive measure since
$X=\bigcup_{\gamma\in\langle P,Q\rangle}\gamma Z$ and each of these
countably many group elements preserves the measure class.

For $s=P,Q$ let $A_s,B_s$ consist of nonroots whose first step is
$s,s^{-1}$, respectively. The edge from $x$ to $sx$ is retained
exactly when $x\in A_s$ or $sx\in B_s$, two disjoint alternatives.
Thus each undirected edge is counted once, and a change of variables
gives
\[
 2(1-\nu(J))
 =\sum_{s=P,Q}\left(m(A_s)+\int_{B_s}(s^{-1})'\,dm\right)
 \le\int_{X\setminus Z}M\,dm<\int_X M\,dm.
\]
The last inequality is strict since $M\ge1$ and $m(Z)>0$.

In (ii) the connectedness relation is Borel by finite-path enumeration.
Let $E_n$ be increasing Borel equivalence relations with finite classes
exhausting it.
The graphs $(G\setminus J)\cap E_n$ have finite components and
their weights increase to $1-\nu(J)$. Hence the infimum in (i) is
at most that in (ii). The reverse inequality follows since finite
components give a hyperfinite relation. Both infima are therefore
at least $1-\tfrac12\int M\,dm$.

Let $G\setminus J_*$ consist of the graph of the optimizer $f|_X$
from Theorem~\ref{th:sharp} and its flip. This is a Borel graph.
Every step of $f$ preserves both $X$ and its complement, so the
connectedness relation is $F_{f|_X}=F_f|_X$. Since $f|_X:X\to X$ is
Borel and at most four-to-one, this relation is hyperfinite
by \cite{DJK} (see \cite[Theorem 3.1]{Moore}).
By uniqueness of simple paths in $G$, two adjacent vertices are
connected in the retained graph exactly when their edge is retained.
Thus $\nu(J_*)=\tfrac12(e_{F_f}(P)+e_{F_f}(Q))=1-\tfrac12\int M\,dm$.
In fact all components of this particular retained forest are
infinite. In a component of size $n$, the $n$ vertices would
select $n$ distinct edges of a tree with only $n-1$ edges.
The strict inequality above rules out attainment in (i) for any cut.

The conclusions are unchanged if either requirement is imposed
on a Borel conull set. Delete the saturation of its null complement,
which is null by quasi-invariance. On the deleted set one can cut
all edges at zero additional cost, leaving only isolated vertices.
\end{proof}

\section{What the holonomy on a Cantor set does not determine}\label{sec:gaps}

We compare two suspensions whose restricted pseudogroups coincide.
The coding of the exceptional minimal set in the projective case
fits the results of \cite[Theorems 1.3 and 6.1]{IM}.
Cantwell and Conlon \cite[\S7]{CC} already use distinct behavior
on opposite sides of a fixed point in examples obstructing Markov
structure. Here the two independent germs survive on each side
separately, which will rule out (M2).

\begin{proposition}\label{prop:gaps}
There are two smooth strongly hyperbolic suspensions over the same
genus-four surface with an identical minimal invariant Cantor set
on the fibre and identical restricted holonomy there. The first
is transversely projective and admits both (M1) and (M2).
The second admits neither and has no transverse projective structure.
\end{proposition}

\begin{proof}
Use new generators $a(x)=x/100$ and $b=RaR^{-1}$, with $R$ as in
Section~\ref{sec:sharp}. Write $A=a^{-1}$, $B=b^{-1}$. For $u>0$ put
\[
 J_a(u)=[-u,u],\quad J_A(u)=\{|x|\ge1/u\}\cup\{\infty\},\quad
 J_b(u)=R J_a(u),\quad J_B(u)=R J_A(u).
\]
Set $I_s=J_s(1/20)$ and $h_s=s^{-1}$. These disjoint arcs have angular
radius $r=\arctan(1/20)$. Their images have the same centers and
radius $\arctan5$, strictly between $\pi/4+r$ and $\pi/2-r$.
Thus $h_s(I_s)$ contains precisely the three allowed arcs, missing
the inverse arc. The transition matrix in the order $a,A,b,B$ is
\[
 \begin{pmatrix}
 1&0&1&1\\0&1&1&1\\1&1&1&0\\1&1&0&1
 \end{pmatrix}.
\]
Each $h_s$ has angular derivative at least $401/104$ on $I_s$,
by minimizing $100(1+x^2)/(1+10000x^2)$ for $|x|\le1/20$ and
rotating. For a reduced word $s_1\cdots s_n$, the arcs
$s_1\cdots s_{n-1}(I_{s_n})$ are nested under extension, with lengths
at most $2r(401/104)^{1-n}$. Distinct infinite words separate at
their first disagreement. This gives a homeomorphism of the one-sided
reduced-word space onto a Cantor set $K$. Write $K_s=K\cap I_s$.
On the clopen pieces we have
\[
 s|_{K_{s^{-1}}}=h_{s^{-1}}|_{K_{s^{-1}}},\qquad
 s|_{K\setminus K_{s^{-1}}}=(h_s|_{K_s})^{-1}.
\]
These are cancellation and insertion of a letter. They prove invariance
and generate every restricted germ. Every orbit meets every cylinder
by inserting a connecting letter avoiding the two possible cancellations.
The saturation is therefore an exceptional minimal set.

For (M1) take $R_s=\intr J_s(11/100)$, $D_s=s^{-1}(R_s)$,
$k_s=s|_{D_s}$, with compact cores $I_s$. For example
$D_a=\{|x|<11\}$ misses $I_A$ and
$k_a^{-1}(I_a)=[-5,5]$ contains the other cores. Rotations give all
four rows. The open ranges are disjoint, and $D_s\cup R_{s^{-1}}$
is the entire circle since $100/11<11$. The original generator is
$k_s$ on the first open set and $k_{s^{-1}}^{-1}$ on the second.
This proves generation on the gaps as well. Here
$D_a\cap R_A=\{100/11<|x|<11\}$. Thus the example uses
the compact-set convention in (M1). It does not satisfy the stronger
condition that each $R_j$ meeting $D_i$ be contained in $D_i$.

For (M2) adapt the side-pairing construction of
\cite[proof of Theorem 6.1, p.~99]{IM} by adding identity branches
on the gaps. Use the four $J_s(1/10)$ with branches $s^{-1}$
and the four closed intervening gaps. Now
$s^{-1}J_s(1/10)$ is the complement of the interior of
$J_{s^{-1}}(1/10)$. Each letter row also reaches every gap, and a
gap row reaches only itself. On $J_{s^{-1}}(1/10)$ use the inverse
letter's forward branch to realize $s$, and on the complementary
closed arc use the inverse of the $s$-branch. At both ends the two
expressions are restrictions of the same global map. For a finite
product, follow each side through the factors. A split can only
be needed at a preimage of a shared endpoint, which these same
formulas place in its branch orbit. The identity branches do not
separate points inside a gap.

For the first suspension add two identity handles. For the second,
within the gap around $\theta=\pi/8$, write $z=10(\theta-\pi/8)$
and take a smooth cutoff $0\le\chi\le1$ equal to one on $[-1,1]$
and zero off $(-2,2)$, with $|\chi'|\le2$. One can mollify a symmetric
piecewise linear cutoff decreasing on $[5/4,7/4]$ with a kernel of
radius less than $1/4$. The whole support is between $\arctan(1/10)$
and $\pi/4-\arctan(1/10)$. Replace the two identity generators by
\[
 z\longmapsto z+\chi(z)z/101,\qquad
 z\longmapsto z+\chi(z)z/103,
\]
extended by the identity. Both derivatives lie in $[9/10,11/10]$,
as the error is at most $5/101$. Each added map $g$ thus satisfies
$g'(\theta)(g^{-1})'(\theta)\le(11/10)(10/9)=11/9$.
Formula~\eqref{eq:rot} for the first two generators uses
$D=(100-1/100)^2/4$. The full derivative product is at most
$(11/9)^2/(1+D)<1$, so Lemma~\ref{lem:metric} supplies both metrics.

The added maps are the identity on an open neighborhood of $K$.
Every intermediate image of a point of $K$ stays in $K$, so deleting
the new letters preserves even the ambient holonomy germs at points
of $K$ and hence their restrictions to $K$. At $z=0$, however, the
two new germs are dilations by $102/101$ and $104/103$.
They generate $\ints^2$ on each side,
as seen by taking the exponent of $101$ in a multiplicative relation.
Moreover, a new generator agrees with the identity on an open arc
but moves points near $z=0$. In any transverse projective structure its
holonomy along the circle would be locally projective throughout,
so the identity on the arc would continue over the connected
circle. This is impossible.

For completeness let $L$ be the leaf through $x_0=\tan(\pi/8)$.
Since $a^n(x_0)\to0\in K$, the saturated set $\overline L$ contains
the whole minimal set. Any complete transversal meets this minimal
set in its interior, even if boundary contacts count for completeness.
There are uncountably many leaves in it, since each fibre orbit is
countable. Only countably many can meet the boundary. In a product
box around such an interior intersection some plaque belongs to $L$.
Consequently $L$ also meets the transversal in its interior.
Conjugation along the leaf and Lemma~\ref{lem:germ} conclude the proof.
\end{proof}

\section{A minimal foliation separating the two definitions}
\label{sec:parabolic}

The difference at endpoints can already be seen in a four-interval
boundary map of Bowen--Series type \cite{BS}. These are the branches for
$\Gamma(2)$ in \cite[\S7.4]{KU}, with the name $B$ exchanged
with $B^{-1}$. We verify the germ condition explicitly.

\begin{proposition}\label{prop:parabolic}
The genus-two suspension of $A(x)=x+2$ and $B(x)=x/(2x+1)$
has a metric as in Lemma~\ref{lem:metric}. Every leaf is dense.
It admits (M2) on the fibre. On no complete transversal can a
family of holonomy maps with pairwise disjoint open ranges generate
full holonomy, even if the family is infinite. In particular (M1) fails.
\end{proposition}

\begin{proof}
The orbit of infinity contains every reduced fraction with odd
numerator and even denominator. Indeed on a coprime
column with odd first and even second coordinate, powers of $A,B$
add even multiples of either coordinate to the other. Reduce the
larger absolute value by the nearest such multiple of the smaller.
The new absolute value is strictly less than the smaller one,
since equality is excluded by parity. This terminates at
$(\pm1,0)$. Such fractions include the nonintegral dyadic rationals
and hence are dense. Also $A^n x\to\infty$ for every finite $x$. Thus every orbit is dense.

In angular coordinates the reciprocal of the derivative product is
$F(\cos^2\theta)F(\sin^2\theta)$, with
\[
 F(z)=(1+4z)^2-16z(1-z)=1-8z+32z^2.
\]
Indeed the two factors for $A^{\pm1}$ before multiplication are
$1+4\cos^2\theta\pm4\sin\theta\cos\theta$, and transposition
interchanges sine and cosine for $B^{\pm1}$. Multiplication gives
\[
 F(z)F(1-z)=9+\big(32z(1-z)-4\big)^2.
\]
Thus the derivative product is at most $1/9$ and
Lemma~\ref{lem:metric} applies.

Use the arcs
\[
 I_A=[1,\infty],\quad I_{A^{-1}}=[-\infty,-1],\quad
 I_B=[0,1],\quad I_{B^{-1}}=[-1,0],
\]
where the two infinities coincide. For $s=A^{\pm1},B^{\pm1}$,
the branch $h_s=s^{-1}$ sends $I_s$ onto the complement of the
interior of $I_{s^{-1}}$. This proves the incidence condition.
Use $h_{s^{-1}}$ on $I_{s^{-1}}$ and $h_s^{-1}$ on that closed
complement to realize $s$. Both expressions agree with $s$ on
their permitted sides at either endpoint. For a finite product
of generators, follow each side through the successive maps,
shrinking the initial half-neighborhood at each step. A split can
only be needed at a preimage of a shared endpoint, which lies in
its branch orbit by the same generator formulas. This proves (M2).

Suppose that holonomy maps $k_r:D_r\to R_r$ with disjoint open
ranges generate the full pseudogroup. Set $f=k_r^{-1}$ on $R_r$.
As the $R_r$ are open and disjoint, this defines a local
homeomorphism on their union regardless of the size of the family.
We leave it undefined elsewhere. The identity
extension in Section~\ref{sec:orbit} is only for Borel relations.
Take $f^0=\id$ on $T$. For every generated germ
$g$ at $x$ there are $i,j\ge0$ and an open neighborhood $W$ of $x$
on which a representative of $g$ satisfies
\[
 W\subseteq\operatorname{dom}(f^j),\qquad
 g(W)\subseteq\operatorname{dom}(f^i),\qquad f^i\circ g=f^j .
\]
Indeed $f k_r=\id$ on $D_r$ and $k_r^{-1}=f$ on $R_r$. Inverting
gives $f^j g^{-1}=f^i$ on $g(W)$. Restrictions and compatible unions
preserve the condition, which is local (cf.~\cite[Lemma 2.1(i)]{Renault}).

For composition, suppose $f^i g=f^j$ on $U$ and $f^k h=f^\ell$ on $V$
with the indicated domains. Work on $W=V\cap h^{-1}(U)$.
If $j\ge k$, then $h(W)\subseteq\operatorname{dom}(f^j)$, so
$f^\ell=f^k h$ takes values in $\operatorname{dom}(f^{j-k})$ and
$f^i gh=f^j h=f^{\ell+j-k}$. If $j<k$, then
$h(W)\subseteq\operatorname{dom}(f^k)$, so $f^i gh=f^j h$ takes
values in $\operatorname{dom}(f^{k-j})$ and $f^{i+k-j}gh=f^\ell$.

Transport the parabolic germ of $A$ at infinity to an interior
point $x$ on the proposed transversal. Such a point exists by
density even if boundary contacts count for completeness. The
transported germ $g$ fixes $x$ and is nontrivial. Thus $i\ne j$,
since for $i=j$ we could shrink $W$ so that $W$ and $g(W)$ lie in
a single neighborhood of injectivity of $f^i$, forcing $g=\id$ on $W$.
By inversion and exchange of indices if necessary, take $k=j-i>0$.
Choose an open neighborhood $U$ of $x$ on which $f^i$ is injective
and shrink $W$ so that $W\cup g(W)\subseteq U$. The point $z=f^ix$
is interior because a local homeomorphism of open sets in a
one-manifold preserves interior points. On the open neighborhood
$f^i(W)\subseteq\operatorname{dom}(f^k)$ of $z$ we have
\[
 f^k=f^i\circ g\circ(f^i|_U)^{-1},\qquad f^k z=z .
\]

The inversion above may interchange $A$ and $A^{-1}$. Both have
an attracting side. In the coordinate $u=1/x$ at infinity,
$A^{\pm1}$ sends $u$ to $u/(1\pm2u)$, mapping every sufficiently
short open interval abutting zero on the side $\pm u>0$ into itself.
Let $\varphi$ be the leafwise conjugacy. Take such an interval $I$
so short that $\varphi(I)\subset W$ and $g=\varphi A^{\pm1}\varphi^{-1}$
there, with the chosen sign. Shrink $I$ further so that
$J=f^i(\varphi(I))\subset f^i(W)$ abuts $z$ and misses its finite cycle.
Then $f^k(J)\subseteq J$, so every $f^{nk}$ is defined on $J$
and maps it into itself.
The dense holonomy orbit of $z$ meets $J$ at some $y$.
The iterate identity for a germ taking $z$ to $y$ gives
$f^a y=f^b z$ for some $a,b\ge0$. Every iterate of $y$ from
time $a$ on is therefore defined and belongs to the cycle.
Taking $nk\ge a$ contradicts $f^{nk}y\in J$.
\end{proof}

\section{Transverse separation}\label{sec:separation}

The suspensions of Theorems~\ref{th:main} and~\ref{th:sharp} are also
weakly hyperbolic in the sense of \cite[p.~6]{Langevin} and
\cite[pp.~8--9]{Hurder}. In contrast, neither suspension of
Proposition~\ref{prop:gaps} is expansive. We give the details since
the no-sink condition alone does not impose a separation rate.

We make the local projection convention in these definitions
explicit. For nearby $x,y$ and a leafwise path from $x$, start with
the local plaque of $y$ and continue it along the path by overlapping
foliated boxes. At each time measure the ambient distance to the
local orthogonal projection onto this continued plaque. We never
minimize over other returns of the same leaf. Stop upon reaching
a fixed small distance $\varepsilon_0$ within the uniform range of
local projection. Let $d_R(x,y)$ be the supremum of these distances
over all times and paths of length at most $R$, in both directions
(interchanging $x$ and $y$). Thus $d_0$ is the transverse distance obtained
at $R=0$. Stopping does not affect separation at smaller scales.

Weak hyperbolicity requires constants $C>0$ and
$0<\varepsilon<\varepsilon_0$ such that for all sufficiently close
pairs in the ambient metric with $d_0>0$,
\[
 d_R\ge\varepsilon \qquad\text{if}\qquad
 R\ge C\log(\varepsilon/d_0).
\]
We take the initial neighborhood small enough that $d_0<\varepsilon$.
Expansivity requires only some $R$ for each such pair, with the same
$\varepsilon$ for all pairs.

Let $y_*$ lie on the local plaque of $y$ over the base point of $x$.
Lift the same base path from $x$ and $y_*$. While the lifts are
close, the second lift lies in the continued plaque. The projection
distance and the distance along the fibre between the lifts are
uniformly comparable. In a finite cover by smaller product boxes,
smooth transversality makes both comparable to the difference of
plaque coordinates. At time zero this applies to both projection
directions, hence also to $d_0$. The comparison is pointwise, so its constants
do not accumulate on overlaps. At the first time the fibre distance
reaches a fixed sufficiently small threshold, the initial segment
itself witnesses a uniform positive separation.

In the metric of Lemma~\ref{lem:metric}, leafwise length equals base
length. Transport along a base path of length $\ell$ is
$e^{\ell\|X\|_\infty}$-bi-Lipschitz for fibre arc length. Indeed,
the logarithmic change of vertical length along each lift is the
integral of $-d_{\Fol} B$ by Section~\ref{sec:metric}. Thus shortest
paths to and from a fixed reference fibre give uniform bounds by
compactness of the base. On that fibre we may use the equivalent
angular metric.

In Theorem~\ref{th:main}, for finite $x$ choose an available translation
$T_u$ with $|x+u|<1/q$. The angular derivative of $aT_u$ at $x$ is
$q(1+x^2)/(1+q^2(x+u)^2)>q/2$, and $a^{-1}$ has derivative $q$ at
infinity. In Theorem~\ref{th:sharp} one of the four letters expands
at each point, as shown in the proof. In either case compactness gives a finite
cover by open arcs and a common $\lambda>1$. On each arc some fixed
word has derivative at least $\lambda$. Let $\Lambda$ bound their
derivatives on the circle. Choose $\kappa>0$ below a Lebesgue
number of the cover with $\Lambda\kappa<\pi/2$. For each arc shorter
than $\kappa$, some word increases its length by a factor of at least
$\lambda$, and the image arc still realizes the angular distance.
Each word is realized by a base loop of uniformly bounded length.

First follow a shortest base path to the reference point. Unless
separation occurs on the way, the lifts arrive at angular distance
at least $c d_0$ for a uniform $c>0$. Iterate the expanding choices
until this distance reaches or exceeds $\kappa$. Unless separation
occurred earlier, this takes at most
$C_0+C_1\log(1/d_0)$ units of leafwise length. The comparison above
gives a fixed separation $\varepsilon$, and shrinking the initial
scale absorbs the additive constant into the stated bound.

For Proposition~\ref{prop:gaps} take the open gap $V$ between
$J_b(1/10)$ and $J_A(1/10)$. By the side-pairing formula, each
nonempty reduced word $w=s_1\circ\cdots\circ s_n$ in the old letters
sends $V$ into the interior of $J_{s_1}(1/10)$. Applying this to
$v^{-1}w$ shows that
$v(V)$ and $w(V)$ are disjoint for different reduced words $v,w$.
The added generators fix all these images pointwise, since
their supports lie in a different gap. For any $\delta>0$ only
finitely many old translates have length at least $\delta$. Shrink
$V$ to an open subinterval of positive length whose images under
those words have length less than $\delta$. All images of this
subinterval under the full action then have length less than $\delta$.
Any initial segment of a base path from the reference point can be
closed by a shortest return path. For two distinct points of this subinterval the uniform
transport bound thus keeps the lifts within $O(\delta)$ at every
time, in either direction. For small $\delta$ there is no exit, so
$d_R=O(\delta)$ for every $R$. This rules out expansivity.

\clearpage
\section*{Scope}
The obstruction uses a unique forward choice on each side and a
requirement to recover the full holonomy or the full leaf relation.
It does not exclude Markov subsystems with dense orbits, or schemes
which may use arbitrary extensions of the branches outside the
partition elements. The Cantor example shows why the restricted
problem alone cannot decide either full presentation question.
The minimal example of Section~\ref{sec:parabolic} admits no
generating family with disjoint open ranges on any complete transversal.
Four closed arcs suffice with the one-sided rule of (M2).

\end{document}